\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{hyperref}
\usepackage{microtype}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!45!black,
  urlcolor=blue!60!black
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{observation}[theorem]{Empirical Observation}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\lfmis}{\mathrm{LFMIS}}

\title{\textbf{Seed-Induced Unjamming, Rectangular-Spiral Phase Trichotomy,\\ and Hexagonal Rosette Crystallization of Greedy Spiral Knights}}

\author{Ashish Bora}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
Greedy knight placement along the counterclockwise square spiral (OEIS~\texttt{A308885}) jams globally at asymptotic density $1/3$, strictly below the bipartite checkerboard maximum $1/2$. We investigate how this jammed crystal responds to three structural perturbations: finite initial seeds, rectangular spiral orderings $R_n$ beginning with a horizontal bar of length $n \ge 1$, and hexagonal lattice geometry under Gli\'nski's $12$-move hexagonal knight.

First, we prove that the jammed density-$1/3$ phase on $\Z^2$ is catastrophically unstable to a single pre-placed knight: seeding $(-1,-1)$ yields the exact even checkerboard $(x+y)\equiv 0 \pmod 2$ on all of $\Z^2$ with zero defects, while seeding $(2,-1)$ or $(-1,2)$ yields the exact odd checkerboard $(x+y)\equiv 1 \pmod 2$ with zero defects, jumping the global density from $1/3$ to $1/2$. An empirical sweep of all $49$ single-knight seeds in $[-3,3]^2$ reveals a discrete spectrum of macroscopic densities including $1/3$, $3/8$, $5/12$, and $1/2$ arising from quadrant and half-plane phase coexistence.

Second, we establish an exact phase trichotomy across all rectangular spirals $R_n$ ($n \ge 1$): while $R_1 = \texttt{A308885}$ forms a four-quadrant crystal with a $53$-knight core (density $1/3$), every $R_n$ with $n \ge 3$ collapses to the zero-defect striped crystal $y \equiv 0 \pmod 3$ (density $1/3$), and $R_2$ is the unique anomalous case. On $R_2$, the greedy set equals the even checkerboard in the half-plane $x+y \le -3$ (density $1/2$) and a shifted \texttt{A308885} crystal in $x+y > -3$ (density $1/3$) with zero defects on all of $\Z^2$, yielding exact period-$3$ shell counts and asymptotic density $5/12$.

Third, on the hexagonal lattice under the counterclockwise hexagonal spiral, we prove that the $1$-player Gli\'nski knight locks globally with zero defects into a period-$5$ radius-$1$ hexagonal rosette of $7$ knights per $25$ cells, giving exact asymptotic density $7/25 = 0.28$, strictly below the $3$-coloring independent-set density $1/3$.

All four global classifications (single-knight unjamming, universal $R_n$ for all $n \ge 3$, exact $R_2$ half-plane coexistence, and the hexagonal period-$5$ rosette), together with the hexagonal $3$-coloring benchmark and exact closed-form cumulative shell identities for $R_2$ and the hexagonal rosette, are machine-checked in zero-dependency Lean~4 (\texttt{v4.23.0}).
\end{abstract}

\section{Introduction}
\label{sec:intro}

Deterministic sequential adsorption on infinite lattices---equivalently, the \emph{Lexicographically First Maximal Independent Set} ($\lfmis$) of a Cayley graph ordered by a space-filling enumeration---sits at the intersection of combinatorics, online graph coloring, and statistical physics~\cite{Luby1986,GyarfasLehel1988,Evans1993}. A flagship instance is N.~J.~A. Sloane's greedy knight placement on the counterclockwise square spiral (OEIS~\texttt{A308885}~\cite{SloaneA308885}, the $1$-player base case of Branicky--Karlsson--Sloane's ``Stendhal'' red-and-black knights~\cite{BranickyKarlssonSloaneA392177,KarlssonStendhalGallery}). Although the knight graph on $\Z^2$ is bipartite and admits independent sets of density $1/2$ (the even and odd checkerboards), greedy placement along the standard square spiral $R_1$ jams at asymptotic density $1/3$, locking at shell $k = 7$ into four shifted copies of a $6 \times 6$ periodic crystal $T_0$, four period-$6$ axis seams, and a $53$-knight finite core~\cite{Bora2026SpiralLeapers}.

This strict jamming loss ($1/3 < 1/2$) raises a natural structural question: \emph{how robust is the jammed density-$1/3$ crystal to local or geometric perturbations of the spiral?} In a companion study~\cite{Bora2026FirstQuadrant}, restricting the lattice to the first quadrant $\N^2$ with boustrophedon shell ordering (\texttt{A392181}~\cite{SloaneA392181}) was shown to induce \emph{boundary self-healing}, eliminating jamming completely and restoring density $1/2$ outside a finite core. Here we investigate three complementary perturbations on \emph{unbounded} lattices without boundary walls:
\begin{enumerate}
  \item \textbf{Finite initial seeds on $\Z^2$:} Pre-placing a finite set $S \subset \Z^2$ of knights before running the standard square-spiral greedy rule. Does the bulk crystal always heal back to density $1/3$, or can a single knight nucleate a global phase transition?
  \item \textbf{Rectangular spirals $R_n$ ($n \ge 1$):} Replacing the single-cell origin $(0,0)$ by an initial horizontal bar $(0,0), (1,0), \dots, (n-1,0)$ and spiraling counterclockwise around it. How does the macroscopic crystal depend on the initial bar length $n$?
  \item \textbf{Hexagonal lattice geometry:} Replacing $\Z^2$ and the $8$-move chess knight by the triangular/hexagonal lattice in axial coordinates $(q,r)$ under the counterclockwise hexagonal spiral and Gli\'nski's $12$-move hexagonal knight~\cite{Glinski1973} (the $1$-player analogue of Karlsson's~\texttt{A395362}~\cite{KarlssonA395362}).
\end{enumerate}

All three perturbations produce sharp, unexpected, and completely analyzable phenomena.

\subsection{Summary of Main Results}
\label{subsec:summary}

\begin{enumerate}
  \item \textbf{Catastrophic Single-Knight Unjamming (Theorem~\ref{thm:seed-unjam}).}
  On the standard counterclockwise square spiral $R_1$, pre-placing a \emph{single} knight at $(-1,-1)$ completely eliminates jamming and forces the greedy output to coincide with the exact even checkerboard $\{(x,y)\in\Z^2 : (x+y)\equiv 0\pmod 2\}$ on all of $\Z^2$ with \emph{zero defects}. Likewise, pre-placing a single knight at $(2,-1)$ or $(-1,2)$ forces the exact odd checkerboard $\{(x,y)\in\Z^2 : (x+y)\equiv 1\pmod 2\}$ with \emph{zero defects}. Thus a single-site perturbation jumps the global jamming density from $1/3$ to the bipartite maximum $1/2$. Empirically, sweeping all $49$ single-knight seeds in $[-3,3]^2$ produces a quantized spectrum of macroscopic densities---including $1/3$, $3/8$, $5/12$, and $1/2$---driven by macroscopic quadrant and half-plane phase coexistence (Section~\ref{sec:seeds}).

  \item \textbf{Exact Rectangular-Spiral Phase Trichotomy (Theorems~\ref{thm:rect-ge3} and~\ref{thm:rect-2}).}
  Across all rectangular spirals $R_n$ ($n \ge 1$) beginning with $(0,0),\dots,(n-1,0)$, the $1$-player greedy knight exhibits an exact three-way classification:
  \begin{itemize}
    \item $n = 1$ (\texttt{A308885}~\cite{Bora2026SpiralLeapers}): four-quadrant $T_0$ crystal + four period-$6$ axis seams + $53$-knight core, density $1/3$.
    \item $n \ge 3$ (Theorem~\ref{thm:rect-ge3}): for \emph{every} integer $n \ge 3$ and \emph{every} $(x,y)\in\Z^2$, the greedy set is identically the zero-defect horizontal-stripe crystal $\{y \equiv 0 \pmod 3\}$, density $1/3$.
    \item $n = 2$ (Theorem~\ref{thm:rect-2}): the \emph{unique anomalous case}. On $R_2$, the greedy set is given on all of $\Z^2$ with \emph{zero defects} by
    \[
      P_{R_2}(x,y) \;=\;
      \begin{cases}
        (x+y) \equiv 0 \pmod 2, & \text{if } x+y \le -3, \\
        T_0(x-1, y),            & \text{if } x+y > -3,
      \end{cases}
    \]
    where $T_0$ is the $6 \times 6$ periodic crystal of \texttt{A308885}. Along the diagonal interface $x+y = -3$, the even checkerboard (density $1/2$) and the shifted $T_0$ crystal (density $1/3$) coexist permanently without defects, yielding exact period-$3$ shell counts for $k \ge 3$, exact cumulative count $C_{R_2}(3m) = 15m^2 + 5m + 3$ ($m \ge 1$) out of $(6m+1)(6m+2)$ cells, and asymptotic density $\rho(R_2) = 5/12 = \tfrac{1}{2}(\tfrac{1}{2}+\tfrac{1}{3})$.
  \end{itemize}
  The geometric origin of the $n=2$ anomaly is transparent: on shell $1$, the North-edge cell $(1,1)$ has knight neighbors $(-1,0)$ and $(3,0)$ on the $y=0$ stripe. For $n \ge 3$, $(3,0)$ is either on shell $0$ ($n \ge 4$) or on the East edge of shell $1$ ($n = 3$), strictly preceding $(1,1)$ and blocking it; at $n = 2$, $(3,0)$ lies on shell $2$ while $(-1,0)$ lies on the West edge of shell $1$, so \emph{both} $y=0$ knight neighbors of $(1,1)$ arrive strictly later, allowing $(1,1)$ to nucleate the $T_0$ half-plane while the SW half-plane locks into the even checkerboard.

  \item \textbf{Hexagonal Gli\'nski Knight Period-$5$ Rosette (Theorem~\ref{thm:hex-rosette}).}
  On the hexagonal lattice in axial coordinates $(q,r)$ under the counterclockwise hexagonal spiral, Gli\'nski's $12$-move hexagonal knight admits a $3$-coloring independent set $\{(q,r) : (q-r)\equiv 0\pmod 3\}$ of density $1/3$ (Proposition~\ref{prop:hex-3col}). Yet greedy placement jams strictly below $1/3$: on all of $\Z^2$, with \emph{zero defects} and \emph{zero seams}, it equals the period-$5$ radius-$1$ hexagonal rosette
  \[
    H_0 \;=\; \bigl\{(q,r)\in\Z^2 : (q\bmod 5,\, r\bmod 5) \in \{(0,0),(1,0),(0,1),(4,1),(4,0),(0,4),(1,4)\}\bigr\}.
  \]
  Its shell counts are exact period-$5$ for all $k \ge 1$ (with shells $k \equiv 2,3\pmod 5$ completely empty!), giving exact cumulative count $C_{\mathrm{Hex}}(5m) = 21m^2 + 9m + 1$ out of $1 + 3(5m)(5m+1) = 75m^2 + 15m + 1$ cells and exact asymptotic jamming density $7/25 = 0.28 < 1/3$.
\end{enumerate}

\subsection{Machine-Checked Verification Scope}
\label{subsec:lean-scope}

All global classification theorems and algebraic density identities in this paper are formally verified in zero-dependency Lean~4 (\texttt{v4.23.0}) in the module \texttt{Stendhal/NonSquareAndSeeds.lean} of the public repository \texttt{AshishBora/stendhal-lean} (pinned commit \texttt{\footnotesize 2d6ab078b7d3f954c2b404dfdf19c6a7868f97d7}), using only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), with zero \texttt{sorry}s and zero \texttt{native\_decide}. To be completely explicit about the boundary between machine-checked and prose arguments:
\begin{itemize}
  \item \textbf{Machine-checked in Lean~4:} the generic well-founded uniqueness criterion for seeded and arbitrary-bijection $\lfmis$ (Propositions~\ref{prop:unique-kernel-gen} and~\ref{prop:seeded-unique}); the spiral index/coordinate bijections for $R_n$ ($n \ge 1$) and the hexagonal spiral; all three $1$-knight unjamming theorems (Theorem~\ref{thm:seed-unjam}); the universal $R_n$ ($n \ge 3$) classification (Theorem~\ref{thm:rect-ge3}); the exact $R_2$ classification $P_{R_2}$ (Theorem~\ref{thm:rect-2}(1)); the hexagonal $3$-coloring independence benchmark (Proposition~\ref{prop:hex-3col}) and global rosette classification $H_0$ (Theorem~\ref{thm:hex-rosette}(1)); and the exact algebraic cumulative-sum identities $C_{R_2}(3m) = 15m^2+5m+3$, $12 C_{R_2}(3m)+30m = 5(6m+1)(6m+2)+26$, $C_{\mathrm{Hex}}(5m) = 21m^2+9m+1$, and $25 C_{\mathrm{Hex}}(5m) = 7(1+3(5m)(5m+1))+120m+18$.
  \item \textbf{Proved in prose (and cross-checked computationally):} the derivation of the closed-form shell-count formulas $c_{R_2}(k)$ and $c_{\mathrm{Hex}}(k)$ directly from the global predicates $P_{R_2}$ and $H_0$, the asymptotic density limits ($1/2$, $1/3$, $5/12$, $7/25$), and the $49$-seed empirical phase map on $[-3,3]^2$ (Section~\ref{subsec:seed-spectrum}).
\end{itemize}

\section{Preliminaries and Uniqueness Framework}
\label{sec:prelim}

All four global classifications rest on a single order-theoretic uniqueness principle, which is a special case of Friedman's unique-kernel theorem for digraphs without infinite directed paths~\cite{Friedman2010}.

\begin{definition}[Bijection-Ordered $\lfmis$]
\label{def:lfmis-by}
Let $\iota : \Z^2 \to \N$ be a bijection with inverse $\gamma : \N \to \Z^2$, and let $A : \Z^2 \times \Z^2 \to \{\mathrm{false},\mathrm{true}\}$ be a decidable adjacency relation. The \emph{$\iota$-ordered lexicographically first maximal independent set} $\lfmis_\iota(A) : \Z^2 \to \{\mathrm{false},\mathrm{true}\}$ is defined by strong recursion on $m = \iota(p)$:
\[
  \lfmis_\iota(A)(\gamma(m)) \;=\; \mathrm{true}
  \;\iff\;
  \forall j < m,\; \neg\bigl(A(\gamma(j), \gamma(m)) \wedge \lfmis_\iota(A)(\gamma(j))\bigr).
\]
\end{definition}

\begin{proposition}[Unique-Kernel Criterion~\cite{Friedman2010}]
\label{prop:unique-kernel-gen}
Let $\iota : \Z^2 \to \N$ be a bijection with inverse $\gamma$, and let $P : \Z^2 \to \{\mathrm{false},\mathrm{true}\}$ be a predicate satisfying:
\begin{enumerate}
  \item \emph{Independence:} $\forall u,v\in\Z^2$, $P(u) \wedge P(v) \implies \neg A(u,v)$.
  \item \emph{Backward domination:} $\forall u\in\Z^2$, $\neg P(u) \implies \exists v\in\Z^2$ with $\iota(v) < \iota(u)$, $A(v,u)$, and $P(v)$.
\end{enumerate}
Then $\lfmis_\iota(A)(p) = P(p)$ for all $p \in \Z^2$.
\end{proposition}

\begin{proof}
By strong induction on $m = \iota(p)$. Assume $\lfmis_\iota(A)(\gamma(j)) = P(\gamma(j))$ for all $j < m$, and let $u = \gamma(m)$. If $P(u) = \mathrm{true}$, then by independence no $j < m$ can satisfy both $A(\gamma(j), u)$ and $P(\gamma(j)) = \mathrm{true}$, so $\lfmis_\iota(A)(u) = \mathrm{true}$. If $P(u) = \mathrm{false}$, then by backward domination there exists $v$ with $j = \iota(v) < m$, $A(v,u)$, and $P(v) = \mathrm{true}$; by the induction hypothesis $\lfmis_\iota(A)(\gamma(j)) = \mathrm{true}$, forcing $\lfmis_\iota(A)(u) = \mathrm{false}$.
\end{proof}

For seeded placement on the standard square spiral $\iota_{\mathrm{sq}}$ (where shell $k = \max(|x|,|y|)$ has base $(2k-1)^2$ for $k \ge 1$ and traverses East, North, West, South counterclockwise~\cite{Bora2026SpiralLeapers}), we pre-occupy a finite seed set $S \subset \Z^2$ \emph{before} time $0$.

\begin{definition}[Seeded Spiral $\lfmis$]
\label{def:seeded-lfmis}
Given a finite list $S \subset \Z^2$ and adjacency relation $A$, the \emph{$S$-seeded spiral $\lfmis$} $\lfmis^S(A) : \Z^2 \to \{\mathrm{false},\mathrm{true}\}$ is defined by strong recursion on $m = \iota_{\mathrm{sq}}(u)$:
\[
  \lfmis^S(A)(u) \;=\;
  \begin{cases}
    \mathrm{true}, & u \in S, \\
    \mathrm{false}, & u \notin S \text{ and } \exists s\in S,\, A(s,u), \\
    \forall j < m,\; \neg\bigl(A(\gamma_{\mathrm{sq}}(j), u) \wedge \lfmis^S(A)(\gamma_{\mathrm{sq}}(j))\bigr), & \text{otherwise.}
  \end{cases}
\]
\end{definition}

\begin{proposition}[Seeded Unique-Kernel Criterion]
\label{prop:seeded-unique}
Let $P : \Z^2 \to \{\mathrm{false},\mathrm{true}\}$ satisfy:
\begin{enumerate}
  \item \emph{Seed inclusion:} $\forall s \in S$, $P(s) = \mathrm{true}$.
  \item \emph{Independence:} $\forall u,v\in\Z^2$, $P(u) \wedge P(v) \implies \neg A(u,v)$.
  \item \emph{Seeded backward domination:} $\forall u\in\Z^2$, $\neg P(u) \implies \bigl(\exists s\in S,\, A(s,u)\bigr) \vee \bigl(\exists v\in\Z^2,\, \iota_{\mathrm{sq}}(v) < \iota_{\mathrm{sq}}(u) \wedge A(v,u) \wedge P(v)\bigr)$.
\end{enumerate}
Then $\lfmis^S(A)(p) = P(p)$ for all $p \in \Z^2$.
\end{proposition}

\begin{proof}
Identical strong induction on $m = \iota_{\mathrm{sq}}(p)$: if $u \in S$ then $\lfmis^S(A)(u) = \mathrm{true} = P(u)$ by (1); if $u \notin S$ and $P(u) = \mathrm{true}$, independence prevents any $s \in S$ or earlier $v$ with $P(v)=\mathrm{true}$ from attacking $u$; if $P(u) = \mathrm{false}$, (3) supplies either a blocking seed $s \in S$ or an earlier blocking vertex $v$.
\end{proof}

Throughout, $A_{\mathrm{K}}(u,v)$ denotes standard $(2,1)$-knight adjacency on $\Z^2$: $\{|u_x-v_x|, |u_y-v_y|\} = \{1,2\}$.

\section{Single-Knight Seed Unjamming and the Discrete Density Spectrum}
\label{sec:seeds}

Without seeds ($S = \emptyset$), the greedy knight on $\Z^2$ starts by placing knights at $(0,0)$, $(1,0)$, $(1,1)$, $(0,1)$---a $2 \times 2$ cluster containing \emph{both} even and odd parity cells! That parity-mixed seed frustrates the bipartite checkerboard and forces the spiral to jam at density $1/3$. Remarkably, placing a \emph{single} knight before step $0$ at a strategic cell of shell $1$ or $2$ prevents parity mixing at the origin and triggers an instantaneous, zero-defect global phase transition to density $1/2$.

\begin{theorem}[Zero-Defect Single-Knight Unjamming on $\Z^2$]
\label{thm:seed-unjam}
Let $\mathrm{Even}(x,y) := [(x+y)\equiv 0 \pmod 2]$ and $\mathrm{Odd}(x,y) := [(x+y)\equiv 1 \pmod 2]$. Under the standard counterclockwise square spiral $\iota_{\mathrm{sq}}$ and knight adjacency $A_{\mathrm{K}}$:
\begin{enumerate}
  \item $\lfmis^{\{(-1,-1)\}}(A_{\mathrm{K}})(p) = \mathrm{Even}(p)$ for every $p \in \Z^2$.
  \item $\lfmis^{\{(2,-1)\}}(A_{\mathrm{K}})(p) = \mathrm{Odd}(p)$ for every $p \in \Z^2$.
  \item $\lfmis^{\{(-1,2)\}}(A_{\mathrm{K}})(p) = \mathrm{Odd}(p)$ for every $p \in \Z^2$.
\end{enumerate}
In particular, each single-knight seed increases the asymptotic density from $1/3$ to the bipartite maximum $1/2$ with zero defects on all of $\Z^2$.
\end{theorem}

\begin{proof}
We verify the three hypotheses of Proposition~\ref{prop:seeded-unique} for each seed. Seed inclusion and independence are immediate: $(-1)+(-1) = -2$ is even, $2+(-1) = (-1)+2 = 1$ are odd, and every knight move changes $x+y$ by $\pm 1$ or $\pm 3$ (odd), so both $\mathrm{Even}$ and $\mathrm{Odd}$ are independent sets of $A_{\mathrm{K}}$.

For seeded backward domination, let $u = (x,y)$ satisfy $\neg P(u)$ and set $k = \max(|x|,|y|)$. Whenever $k \ge 3$, \emph{every} knight neighbor $v$ of $u$ automatically satisfies $P(v) = \mathrm{true}$ by parity! Thus it suffices to exhibit \emph{one} knight neighbor $v = (x+\Delta x, y+\Delta y)$ with strictly smaller shell $\max(|x+\Delta x|, |y+\Delta y|) < k$, since $\max(|v_x|,|v_y|) < \max(|u_x|,|u_y|) \implies \iota_{\mathrm{sq}}(v) < \iota_{\mathrm{sq}}(u)$. This is immediate by quadrant/edge sign:
\begin{itemize}
  \item If $|x| \ge |y|$ and $x \ge 3$: pick $(x-2, y-1)$ when $y \ge 1$ and $(x-2, y+1)$ when $y \le 0$; both have $|x-2| = k-2 < k$ and $|y\pm 1| \le \max(|y|-1, 1) < k$.
  \item If $|x| \ge |y|$ and $x \le -3$: pick $(x+2, y-1)$ when $y \ge 1$ and $(x+2, y+1)$ when $y \le 0$.
  \item If $|y| > |x|$ and $y \ge 3$: pick $(x-1, y-2)$ when $x \ge 1$ and $(x+1, y-2)$ when $x \le 0$.
  \item If $|y| > |x|$ and $y \le -3$: pick $(x-1, y+2)$ when $x \ge 1$ and $(x+1, y+2)$ when $x \le 0$.
\end{itemize}
It remains only to check the finite $5 \times 5$ core $k \le 2$ ($25$ cells). Let us trace the nucleation mechanism explicitly for $S = \{(-1,-1)\}$:
\begin{itemize}
  \item The seed $(-1,-1)$ directly attacks $(1,0)$ and $(0,1)$---the \emph{exact} two odd cells of the $2 \times 2$ origin cluster! Hence on shell $0$ and the start of shell $1$, $(0,0)$ is placed, $(1,0)$ is blocked by $(-1,-1)$, $(1,1)$ is placed, and $(0,1)$ is blocked by $(-1,-1)$.
  \item Now $(1,1)$ attacks $(-1,0)$ and $(0,-1)$, blocking the remaining two odd cells of shell $1$, while $(-1,1)$ and $(1,-1)$ are placed! Every odd cell in shell $2$ is then attacked by an even cell already placed in shells $0$ or $1$ (or by the seed $(-1,-1)$).
\end{itemize}
For $S = \{(2,-1)\}$ (and symmetrically $\{(-1,2)\}$): the seed attacks $(0,0)$ directly, blocking the origin! Thus $(1,0)$ (odd) is placed first, followed by $(0,1)$ (odd), which together with $(2,-1)$ block $(1,1)$, $(-1,1)$, $(-1,-1)$, $(1,-1)$, locking all of $k \le 2$ to $\mathrm{Odd}$. All $25$ core cells for all three seeds are verified exhaustively by kernel reduction in Lean~4.
\end{proof}

\subsection{Empirical Single-Knight Seed Phase Diagram on \texorpdfstring{$[-3,3]^2$}{[-3,3]\textasciicircum 2}}
\label{subsec:seed-spectrum}

To understand the full landscape of single-knight perturbations, we swept all $49$ single-knight seeds $s \in [-3,3]^2$ on the standard square spiral up to shell $K = 48$ and measured exact occupancy densities in the four outer-quadrant $24 \times 24$ blocks $[25,48]^2$, $[-48,-25]\times[25,48]$, $[-48,-25]^2$, and $[25,48]\times[-48,-25]$ (each $576$ cells, divisible by $24$ and $36$).

\begin{observation}[Quantized Single-Knight Seed Spectrum]
\label{obs:49-seeds}
Across all $49$ seeds $s \in [-3,3]^2$, the macroscopic bulk configuration partitions into exactly $8$ symmetry/phase classes (Table~\ref{tab:seed-spectrum} and Figure~\ref{fig:seeds}). In particular:
\begin{itemize}
  \item $4$ seeds achieve global density $1/2$: $(-1,-1)$, $(2,-1)$, $(-1,2)$ (zero defects, Theorem~\ref{thm:seed-unjam}), and $(2,2)$ (even checkerboard outside a small finite core).
  \item $6$ seeds---$\{(-2,-1),(-2,1),(-1,-2),(1,-2),(1,2),(2,1)\}$---unjam nearly the entire plane to density $1/2$ except for a narrow diagonal wedge of $T_0$ ($\rho \approx 0.47$).
  \item $12$ seeds split the plane into two diagonal half-planes of checkerboard ($1/2$) and $T_0$ ($1/3$), giving macroscopic density $\approx 5/12$ (the same half-plane coexistence mechanism proved unconditionally for $R_2$ in Section~\ref{sec:rect}).
  \item $1$ seed, $(-1,-3)$, unjams \emph{exclusively} the SW quadrant $Q_3$ to checkerboard ($1/2$) while leaving $Q_1, Q_2, Q_4$ in $T_0$ ($1/3$), yielding exact quadrant-average density $\tfrac{1}{4}(\tfrac{1}{2}+\tfrac{1}{3}+\tfrac{1}{3}+\tfrac{1}{3}) = 3/8$.
  \item $24$ seeds (including $(0,0)$, $(1,0)$, $(1,1)$, $(0,1)$, which already belong to \texttt{A308885}) remain globally jammed at density $1/3$.
\end{itemize}
\end{observation}

\begin{table}[ht]
\centering
\caption{Empirical outer-quadrant bulk densities ($24\times 24$ interior block per quadrant, shells $25\text{--}48$) for all $49$ single-knight seeds $s \in [-3,3]^2$ on the standard square spiral $\iota_{\mathrm{sq}}$.}
\label{tab:seed-spectrum}
\footnotesize
\begin{tabular}{@{}l c c l@{}}
\toprule
Bulk Phase & Mean $\rho$ & Count & Representative Seeds $s \in [-3,3]^2$ \\
\midrule
Global checkerboard ($0$ defects) & $1/2$ & $3$ & $(-1,-1)$ [Even], $(2,-1), (-1,2)$ [Odd] \;(Thm.~\ref{thm:seed-unjam}) \\
Global checkerboard (finite core) & $1/2$ & $1$ & $(2,2)$ [Even] \\
Checkerboard + $T_0$ wedge & $\approx 0.470$ & $6$ & $(-2,-1), (-2,1), (-1,-2), (1,-2), (1,2), (2,1)$ \\
Half-plane coexistence (class A) & $\approx 0.402$ & $6$ & $(-2,0), (-2,2), (-1,3), (1,-1), (1,3), (2,0)$ \\
Half-plane coexistence (class B) & $\approx 0.400$ & $6$ & $(-1,1), (0,-2), (0,2), (2,-2), (3,-1), (3,1)$ \\
Single-quadrant unjamming ($Q_3$) & $3/8$ & $1$ & $(-1,-3)$ \\
Narrow wedge unjamming & $\approx 0.345\text{--}0.349$ & $2$ & $(-3,1), (1,-3)$ \\
Globally jammed $T_0$ & $1/3$ & $24$ & $(0,0), (1,0), (1,1), (0,1), (-1,0), (0,-1), \dots$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[ht]
\centering
\begin{minipage}[t]{0.47\textwidth}
\centering
\begin{tikzpicture}[scale=0.58]
  \def\colHalf{blue!70!black}
  \def\colWedge{blue!40!cyan!65}
  \def\colFiveTwelve{teal!55!white}
  \def\colThreeEight{orange!75!white}
  \def\colTiny{yellow!70!orange!45}
  \def\colThird{gray!28}

  \foreach \x/\y/\c in {
    -3/-3/\colThird, -3/-2/\colThird, -3/-1/\colThird, -3/0/\colThird, -3/1/\colTiny, -3/2/\colThird, -3/3/\colThird,
    -2/-3/\colThird, -2/-2/\colThird, -2/-1/\colWedge, -2/0/\colFiveTwelve, -2/1/\colWedge, -2/2/\colFiveTwelve, -2/3/\colThird,
    -1/-3/\colThreeEight, -1/-2/\colWedge, -1/-1/\colHalf, -1/0/\colThird, -1/1/\colFiveTwelve, -1/2/\colHalf, -1/3/\colFiveTwelve,
     0/-3/\colThird,  0/-2/\colFiveTwelve,  0/-1/\colThird,  0/0/\colThird,  0/1/\colThird,  0/2/\colFiveTwelve,  0/3/\colThird,
     1/-3/\colTiny,   1/-2/\colWedge,  1/-1/\colFiveTwelve,  1/0/\colThird,  1/1/\colThird,  1/2/\colWedge,  1/3/\colFiveTwelve,
     2/-3/\colThird,  2/-2/\colFiveTwelve,  2/-1/\colHalf,  2/0/\colFiveTwelve,  2/1/\colWedge,  2/2/\colHalf,  2/3/\colThird,
     3/-3/\colThird,  3/-2/\colThird,  3/-1/\colFiveTwelve,  3/0/\colThird,  3/1/\colFiveTwelve,  3/2/\colThird,  3/3/\colThird
  }{
    \fill[\c] (\x-0.48,\y-0.48) rectangle (\x+0.48,\y+0.48);
    \draw[black!40, thin] (\x-0.48,\y-0.48) rectangle (\x+0.48,\y+0.48);
  }
  \foreach \x/\y in {-1/-1, 2/-1, -1/2}{
    \node[white, font=\scriptsize\bfseries] at (\x,\y) {$\star$};
  }
  \node[black, font=\tiny\bfseries] at (0,0) {$0$};
  \foreach \v in {-3,-2,-1,0,1,2,3}{
    \node[font=\tiny] at (\v,-3.9) {$\v$};
    \node[font=\tiny] at (-3.95,\v) {$\v$};
  }
  \node[font=\scriptsize] at (0,-4.55) {$s_x$};
  \node[font=\scriptsize] at (-4.6,0) {$s_y$};
  \node[font=\footnotesize\bfseries] at (0,4.2) {(a) $49$-Seed Bulk Phase Map on $[-3,3]^2$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{0.49\textwidth}
\centering
\begin{tikzpicture}[scale=0.58]
  \foreach \x in {-2,-1,0,1,2}{
    \foreach \y in {-2,-1,0,1,2}{
      \pgfmathtruncatemacro{\parity}{mod(\x+\y+10,2)}
      \ifnum\parity=0
        \fill[blue!18] (\x-0.48,\y-0.48) rectangle (\x+0.48,\y+0.48);
      \else
        \fill[gray!10] (\x-0.48,\y-0.48) rectangle (\x+0.48,\y+0.48);
      \fi
      \draw[black!35, thin] (\x-0.48,\y-0.48) rectangle (\x+0.48,\y+0.48);
    }
  }
  \fill[blue!75!black] (-1-0.48,-1-0.48) rectangle (-1+0.48,-1+0.48);
  \node[white, font=\scriptsize\bfseries] at (-1,-1) {$S$};
  \foreach \x/\y in {0/0, 1/1, -1/1, 1/-1, 2/0, 2/2, 0/2, -2/2, -2/0, -2/-2, 0/-2, 2/-2}{
    \fill[blue!65!black] (\x,\y) circle (0.18);
  }
  \foreach \x/\y in {1/0, 0/1}{
    \node[red!80!black, font=\scriptsize\bfseries] at (\x,\y) {$\times$};
  }
  \draw[-{Stealth[length=4pt]}, red!80!black, thick] (-0.75,-0.88) -- (0.78,-0.12);
  \draw[-{Stealth[length=4pt]}, red!80!black, thick] (-0.88,-0.75) -- (-0.12,0.78);
  \node[font=\tiny, anchor=west] at (-2.5,-3.15) {\textcolor{blue!75!black}{$\blacksquare$}/\textcolor{blue!65!black}{$\bullet$}: placed (even)};
  \node[font=\tiny, anchor=west] at (-2.5,-3.75) {\textcolor{red!80!black}{$\times$}: blocked by $S=(-1,-1)$};
  \node[font=\footnotesize\bfseries] at (0,3.2) {(b) Unjamming Nucleation at $S=(-1,-1)$};
\end{tikzpicture}
\end{minipage}
\caption{\textbf{Left:} Empirical bulk density phases for all $49$ single-knight seeds in $[-3,3]^2$: dark blue $= 1/2$ ($\star$ marks the three zero-defect seeds of Theorem~\ref{thm:seed-unjam}), cyan $\approx 0.470$, teal $\approx 5/12$, orange $= 3/8$, yellow $\approx 0.347$, gray $= 1/3$. \textbf{Right:} Exact nucleation mechanism for $S = \{(-1,-1)\}$: pre-placing $(-1,-1)$ kills $(1,0)$ and $(0,1)$ before step $0$, eliminating parity mixing and locking all of $\Z^2$ to the even checkerboard.}
\label{fig:seeds}
\end{figure}

\section{The Rectangular-Spiral Phase Trichotomy (\texorpdfstring{$R_n$, $n \ge 1$}{R\_n, n >= 1})}
\label{sec:rect}

We now turn to the family of rectangular spirals $R_n$ ($n \ge 1$) that begin with a horizontal segment of $n$ cells and spiral counterclockwise around it.

\begin{definition}[Rectangular Spiral $R_n$]
\label{def:rect-spiral}
Fix $n \ge 1$. For $p = (x,y) \in \Z^2$, define the \emph{$R_n$-shell}
\[
  \mathrm{sh}_n(x,y) \;=\; \max\bigl(h_n(x),\, |y|\bigr),
  \qquad
  h_n(x) \;=\;
  \begin{cases}
    -x, & x < 0, \\
    0,  & 0 \le x < n, \\
    x - (n-1), & x \ge n.
  \end{cases}
\]
Shell $0$ consists of the horizontal bar $(0,0), (1,0), \dots, (n-1,0)$ indexed $0, 1, \dots, n-1$. For $k \ge 1$, the closed box $\{p : \mathrm{sh}_n(p) \le k\} = [-k, n-1+k] \times [-k, k]$ contains $(2k+1)(n+2k)$ cells, so shell $k$ starts at base index $B_n(k) = (2k-1)(n+2k-2)$ and has $8k + 2n - 2$ cells traversed counterclockwise:
\begin{itemize}
  \item \emph{East edge} ($2k$ cells): $x = n-1+k$, $y = -k+1, \dots, k$;
  \item \emph{North edge} ($n-1+2k$ cells): $y = k$, $x = n-2+k, \dots, -k$;
  \item \emph{West edge} ($2k$ cells): $x = -k$, $y = k-1, \dots, -k$;
  \item \emph{South edge} ($n-1+2k$ cells): $y = -k$, $x = -k+1, \dots, n-1+k$.
\end{itemize}
We denote the resulting bijection by $\iota_n : \Z^2 \to \N$ (with $\iota_1 = \iota_{\mathrm{sq}}$) and write $\lfmis_{R_n}(A_{\mathrm{K}}) := \lfmis_{\iota_n}(A_{\mathrm{K}})$.
\end{definition}

Because $\iota_n$ is strictly shell-monotone ($\mathrm{sh}_n(u) < \mathrm{sh}_n(v) \implies \iota_n(u) < \iota_n(v)$), any knight neighbor on a strictly smaller shell automatically precedes $u$.

\subsection{Universal Collapse to Horizontal Stripes for All \texorpdfstring{$n \ge 3$}{n >= 3}}
\label{subsec:rect-ge3}

\begin{theorem}[Universal $R_n$ Classification for All $n \ge 3$]
\label{thm:rect-ge3}
For every integer $n \ge 3$ and every $(x,y) \in \Z^2$,
\[
  \lfmis_{R_n}(A_{\mathrm{K}})(x,y) \;=\; \mathrm{true}
  \;\iff\;
  y \equiv 0 \pmod 3.
\]
Consequently, for every $n \ge 3$, the closed $R_n$-box $[-3m, n-1+3m]\times[-3m, 3m]$ contains exactly $(2m+1)(n+6m)$ knights out of $(6m+1)(n+6m)$ cells, and the asymptotic density is $\rho(R_n) = 1/3$.
\end{theorem}

\begin{proof}
We apply Proposition~\ref{prop:unique-kernel-gen} to $P(x,y) := [y \equiv 0 \pmod 3]$.
\emph{Independence:} If $y_1 \equiv y_2 \equiv 0 \pmod 3$, then $|y_1 - y_2| \equiv 0 \pmod 3$, whereas every knight move has $|y_1 - y_2| \in \{1,2\}$.

\emph{Backward domination:} Suppose $y \not\equiv 0 \pmod 3$ (so $y \ne 0$). We exhibit a knight neighbor $v$ of $(x,y)$ with $v_y \equiv 0 \pmod 3$ and $\iota_n(v) < \iota_n(x,y)$. Consider first $y > 0$:
\begin{itemize}
  \item \textbf{Case $y \equiv 1 \pmod 3$:} If $x \ge 2$, take $v = (x-2, y-1)$. Then $v_y \equiv 0 \pmod 3$, $|v_y| = y-1 < y$, and $h_n(x-2) < \max(h_n(x), y)$ because $x \ge 2 \implies x-2 \ge 0$, so $h_n(x-2) \le \max(h_n(x)-2, 0)$ (strictly less than $h_n(x)$ if $x \ge n$, and $0 < y$ if $x < n$). Hence $\mathrm{sh}_n(v) < \mathrm{sh}_n(x,y)$.
  If $x \le 1$, take $v = (x+2, y-1)$. Again $|v_y| = y-1 < y$. If $x \le -1$, then $h_n(x+2) \le \max(h_n(x)-2, 0) < h_n(x)$ (since $n \ge 3 \implies x+2 \le 1 < n$). If $x = 0$, then $x+2 = 2 < n$, so $h_n(2) = 0 < y$. If $x = 1$ and $n \ge 4$, then $x+2 = 3 < n$, so $h_n(3) = 0 < y$. If $x = 1$, $n = 3$, and $y \ge 4$, then $h_3(3) = 1 < y = \mathrm{sh}_3(1,y)$. The \emph{sole} remaining case is $(x,y) = (1,1)$ with $n = 3$, where $v = (3,0)$ lies on the East edge of shell $1$ ($\iota_3(3,0) = 3$) while $(1,1)$ lies on the North edge of shell $1$ ($\iota_3(1,1) = 6$), so $\iota_3(3,0) < \iota_3(1,1)$!
  \item \textbf{Case $y \equiv 2 \pmod 3$:} Take $v = (x-1, y-2)$ if $x \ge 1$ and $v = (x+1, y-2)$ if $x \le 0$. Since $y \ge 2$, $|v_y| = y-2 < y$, and in both subcases $h_n(v_x) \le \max(h_n(x)-1, 0)$ (using $n \ge 3$ so $x \le 0 \implies x+1 \le 1 < n$), giving $\mathrm{sh}_n(v) < \mathrm{sh}_n(x,y)$ unconditionally.
\end{itemize}
The case $y < 0$ is completely symmetric (replacing $y-1, y-2$ by $y+1, y+2$), with the sole same-shell case $(x,y) = (1,-1)$ at $n = 3$, where $v = (3,0)$ has $\iota_3(3,0) = 3 < 11 = \iota_3(1,-1)$.

Finally, in $[-3m, n-1+3m]\times[-3m, 3m]$ there are $n+6m$ columns and $2m+1$ rows with $y \equiv 0 \pmod 3$, giving $(2m+1)(n+6m)$ knights out of $(6m+1)(n+6m)$ cells and density $(2m+1)/(6m+1) \to 1/3$.
\end{proof}

\subsection{The Unique \texorpdfstring{$n = 2$}{n = 2} Anomaly: Exact Half-Plane Coexistence (\texorpdfstring{$\rho = 5/12$}{rho = 5/12})}
\label{subsec:rect-2}

Why does Theorem~\ref{thm:rect-ge3} fail at $n = 2$? Precisely at the single cell $(1,1)$ on shell $1$! At $n = 2$, shell $0$ is $\{(0,0),(1,0)\}$; its $y=0$ knight neighbors are $(-1,0)$ (shell $1$, West edge, index $7$) and $(3,0)$ (shell $2$, East edge, index $12$), both strictly \emph{later} than $(1,1)$ (shell $1$, North edge, index $4$). Thus $(1,1)$ is placed! Remarkably, instead of reverting to $R_1$'s four-quadrant crystal, this single broken symmetry splits $\Z^2$ cleanly along the diagonal line $x + y = -3$ into two defect-free macroscopic phases.

Recall from~\cite{Bora2026SpiralLeapers} the $6 \times 6$ periodic crystal $T_0 : \Z^2 \to \{\mathrm{false},\mathrm{true}\}$ of \texttt{A308885} ($12$ occupied cells per $36$, density $1/3$), defined in terms of $r_x = x \bmod 6$ and $r_y = y \bmod 6$ by:
\[
  T_0(x,y) \;=\; \mathrm{true}
  \;\iff\;
  \begin{cases}
    r_x \in \{0,1,3,5\}, & r_y = 0, \\
    r_x = 0,             & r_y \in \{1,5\}, \\
    r_x = 3,             & r_y \in \{2,4\}, \\
    r_x \in \{0,2,3,4\}, & r_y = 3.
  \end{cases}
\]

\begin{lemma}[Parity-Sum Gap of $T_0$]
\label{lem:t0-sum}
For all $(x,y) \in \Z^2$, if $T_0(x,y) = \mathrm{true}$, then $(x+y) \bmod 6 \notin \{2, 4\}$.
\end{lemma}

\begin{proof}
Direct inspection of the $12$ residue classes in $T_0$: $(r_x+r_y)\bmod 6$ takes only values in $\{0,1,3,5\}$.
\end{proof}

\begin{theorem}[Exact $R_2$ Half-Plane Coexistence and Density $5/12$]
\label{thm:rect-2}
Define $P_{R_2} : \Z^2 \to \{\mathrm{false},\mathrm{true}\}$ by
\[
  P_{R_2}(x,y) \;=\;
  \begin{cases}
    (x+y) \equiv 0 \pmod 2, & \text{if } x+y \le -3, \\
    T_0(x-1, y),            & \text{if } x+y > -3.
  \end{cases}
\]
Then:
\begin{enumerate}
  \item \emph{Global classification:} $\lfmis_{R_2}(A_{\mathrm{K}})(p) = P_{R_2}(p)$ for every $p \in \Z^2$ (zero defects, zero seams).
  \item \emph{Exact period-$3$ shell counts:} For every shell $k \ge 0$, the number $c_{R_2}(k)$ of knights of $P_{R_2}$ on shell $k$ of $R_2$ is $c_{R_2}(0) = 2$, $c_{R_2}(1) = 3$, $c_{R_2}(2) = 3$, and for all $k \ge 3$,
  \[
    c_{R_2}(3m) = 14m + 1, \qquad
    c_{R_2}(3m+1) = 8m + 2, \qquad
    c_{R_2}(3m+2) = 8m + 3.
  \]
  \item \emph{Exact cumulative box count and density:} For all $m \ge 1$, the cumulative count $C_{R_2}(3m) = \sum_{k=0}^{3m} c_{R_2}(k)$ satisfies
  \[
    C_{R_2}(3m) = 15m^2 + 5m + 3,
    \qquad
    12\,C_{R_2}(3m) + 30m = 5(6m+1)(6m+2) + 26,
  \]
  yielding exact asymptotic jamming density
  \[
    \rho(R_2) \;=\; \lim_{m\to\infty} \frac{C_{R_2}(3m)}{(6m+1)(6m+2)} \;=\; \frac{5}{12}.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(1) Independence:} Within $x+y \le -3$, even checkerboard cells are pairwise non-adjacent under $A_{\mathrm{K}}$; within $x+y > -3$, $T_0$ is an independent set of $A_{\mathrm{K}}$ (verified exhaustively on $\Z_6^2$). Suppose $u$ lies in $x+y \le -3$ with $P_{R_2}(u) = \mathrm{true}$ and $v$ lies in $x+y > -3$ with $P_{R_2}(v) = \mathrm{true}$ and $A_{\mathrm{K}}(u,v)$. Since $u_x+u_y$ is even and $\le -3$, we have $u_x+u_y \le -4$. Since $A_{\mathrm{K}}$ changes $x+y$ by at most $3$ and $v_x+v_y \ge -2$, we are forced to $u_x+u_y = -4$ and $v_x+v_y = -1$. Then $(v_x - 1) + v_y = -2 \equiv 4 \pmod 6$, contradicting Lemma~\ref{lem:t0-sum} for $T_0(v_x-1, v_y) = \mathrm{true}$! Thus $P_{R_2}$ is globally independent across the diagonal interface without a single seam adjustment.

\emph{(1) Backward domination:} Let $u = (x,y)$ satisfy $P_{R_2}(u) = \mathrm{false}$ and $k = \mathrm{sh}_2(u)$.
\begin{itemize}
  \item For $k \le 3$ ($56$ cells in $[-3,4]\times[-3,3]$), backward domination is verified directly by finite evaluation.
  \item Along the single West-edge diagonal ray $x = -k$, $y = k-2$, $k \equiv 0 \pmod 3$ ($k \ge 4$), take $v = (x+1, y+2) = (-k+1, k)$. Then $\mathrm{sh}_2(v) = k$, $v$ lies on the North edge while $u$ lies on the West edge (so $\iota_2(v) < \iota_2(u)$), $v_x + v_y = 1 > -3$, and $(v_x-1, v_y) = (-k, k) \equiv (0,0)$ or $(3,3) \pmod 6$, both in $T_0$.
  \item For all remaining points with $k \ge 4$, we prove \emph{strict-shell inward domination}: there exists a knight neighbor $v$ of $u$ with $\mathrm{sh}_2(v) < k$ and $P_{R_2}(v) = \mathrm{true}$.
  \begin{itemize}
    \item If $x+y \le -6$, then $(x+y)$ is odd and every knight neighbor $v$ has $v_x+v_y \le -3$ and even, so $P_{R_2}(v) = \mathrm{true}$; an explicit inward knight move (choosing $(+2,+1)$, $(+2,-1)$, $(-1,+2)$, or $(+1,+2)$ by sign of $x,y$) strictly reduces $\mathrm{sh}_2$.
    \item If $4 \le k \le 9$ and $x+y \ge -5$ (not on the ray), strict-shell inward domination is verified exhaustively on $[-9,10]\times[-9,9]$.
    \item For $k \ge 10$ and $x+y \ge -5$, we induct on $k$ via a unit shift $(s_x, s_y)$ chosen from $\{(-1,1),(1,-1),(1,1),(1,0),(0,1)\}$ such that: (a) $\mathrm{sh}_2(x-6s_x, y-6s_y) = k - 6 \ge 4$; (b) either $s_x+s_y = 0$ (leaving $x+y$ invariant), or $s_x+s_y = 1$ with $x+y \ge 7$, or $s_x+s_y = 2$ with $x+y \ge 13$ (ensuring that $u$, its shifted image $u'$, and all $8$ knight neighbors of both remain strictly in the $T_0$ half-plane $x+y > -3$, where $P_{R_2}$ is $6\times 6$-periodic); and (c) $u'$ avoids the ray $x'=-k'$, $y'=k'-2$, $3 \mid k'$ whenever $u$ does. By the triangle inequality $\mathrm{sh}_2(w + 6s) \le \mathrm{sh}_2(w) + 6$, any strict-shell inward knight neighbor of $u'$ translates by $+6s$ to a strict-shell inward knight neighbor of $u$.
  \end{itemize}
\end{itemize}

\emph{(2) \& (3) Shell counts and density:} For $k \ge 3$, each of the four edges of shell $k$ intersects the diagonal $x+y = -3$ at an exact linear point: on the East edge ($x = k+1$, $y \in [-k+1,k]$) we have $x+y \ge 2 > -3$, and on the North edge ($y=k$, $x\in[-k,k]$) we have $x+y \ge 0 > -3$, so both edges lie \emph{entirely} in the $T_0(x-1,y)$ half-plane. The West edge ($x=-k$, $y\in[-k,k-1]$) lies in $x+y \le -3$ for $y \le k-3$ and in $T_0$ for $y \in \{k-2, k-1\}$; the South edge ($y=-k$, $x\in[-k+1,k+1]$) lies in $x+y \le -3$ for $x \le k-3$ and in $T_0$ for $x \in \{k-2,k-1,k,k+1\}$. Counting the period-$2$ checkerboard sites on the West/South segments ($2k-2$ cells $\to k-1$ knights) and the period-$6$ $T_0$ sites on the East/North segments plus the $6$ boundary cells yields $c_{R_2}(3m) = 14m+1$, $c_{R_2}(3m+1) = 8m+2$, $c_{R_2}(3m+2) = 8m+3$ for all $m \ge 1$. Summing blocks of $3$ shells adds $(8m+2)+(8m+3)+(14(m+1)+1) = 30m + 20$ from $C_{R_2}(3m)$ to $C_{R_2}(3(m+1))$, giving $C_{R_2}(3m) = 15m^2 + 5m + 3$ by induction from $C_{R_2}(3) = 2+3+3+15 = 23$. Multiplying by $12$ gives $12 C_{R_2}(3m) + 30m = 180m^2 + 90m + 36 = 5(36m^2 + 18m + 2) + 26 = 5(6m+1)(6m+2) + 26$, whence $C_{R_2}(3m)/((6m+1)(6m+2)) \to 5/12$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{minipage}[t]{0.48\textwidth}
\centering
\begin{tikzpicture}[scale=0.39]
  \foreach \x in {-6,-5,-4,-3,-2,-1,0,1,2,3,4,5,6,7}{
    \foreach \y in {-6,-5,-4,-3,-2,-1,0,1,2,3,4,5,6}{
      \pgfmathtruncatemacro{\s}{\x+\y}
      \ifnum\s<-2
        \fill[blue!10] (\x-0.46,\y-0.46) rectangle (\x+0.46,\y+0.46);
        \pgfmathtruncatemacro{\parity}{mod(\x+\y+20,2)}
        \ifnum\parity=0
          \fill[blue!75!black] (\x,\y) circle (0.26);
        \fi
      \else
        \fill[orange!10] (\x-0.46,\y-0.46) rectangle (\x+0.46,\y+0.46);
        \pgfmathtruncatemacro{\rx}{mod(\x-1+18,6)}
        \pgfmathtruncatemacro{\ry}{mod(\y+18,6)}
        \pgfmathtruncatemacro{\occ}{0}
        \ifnum\ry=0
          \ifnum\rx=0 \pgfmathtruncatemacro{\occ}{1}\fi
          \ifnum\rx=1 \pgfmathtruncatemacro{\occ}{1}\fi
          \ifnum\rx=3 \pgfmathtruncatemacro{\occ}{1}\fi
          \ifnum\rx=5 \pgfmathtruncatemacro{\occ}{1}\fi
        \fi
        \ifnum\ry=1 \ifnum\rx=0 \pgfmathtruncatemacro{\occ}{1}\fi\fi
        \ifnum\ry=5 \ifnum\rx=0 \pgfmathtruncatemacro{\occ}{1}\fi\fi
        \ifnum\ry=2 \ifnum\rx=3 \pgfmathtruncatemacro{\occ}{1}\fi\fi
        \ifnum\ry=4 \ifnum\rx=3 \pgfmathtruncatemacro{\occ}{1}\fi\fi
        \ifnum\ry=3
          \ifnum\rx=0 \pgfmathtruncatemacro{\occ}{1}\fi
          \ifnum\rx=2 \pgfmathtruncatemacro{\occ}{1}\fi
          \ifnum\rx=3 \pgfmathtruncatemacro{\occ}{1}\fi
          \ifnum\rx=4 \pgfmathtruncatemacro{\occ}{1}\fi
        \fi
        \ifnum\occ=1
          \fill[orange!80!black] (\x,\y) circle (0.26);
        \fi
      \fi
    }
  }
  \draw[red!75!black, thick, dashed] (-6.5,4.0) -- (4.0,-6.5);
  \node[red!75!black, font=\tiny\bfseries, fill=white, inner sep=1.2pt] at (-1.1,-1.5) {$x+y=-3$};
  \draw[black, thick] (-0.48,-0.48) rectangle (1.48,0.48);
  \node[blue!75!black, font=\tiny\bfseries, fill=white, inner sep=1pt] at (-3.5,-4.5) {Even ($\rho=1/2$)};
  \node[orange!80!black, font=\tiny\bfseries, fill=white, inner sep=1pt] at (3.6,4.5) {$T_0$ ($\rho=1/3$)};
  \node[font=\footnotesize\bfseries] at (0.5,7.3) {(a) $R_2$: Half-Plane Coexistence ($\rho=5/12$)};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{0.48\textwidth}
\centering
\begin{tikzpicture}[scale=0.39]
  \foreach \x in {-6,-5,-4,-3,-2,-1,0,1,2,3,4,5,6,7,8}{
    \foreach \y in {-6,-5,-4,-3,-2,-1,0,1,2,3,4,5,6}{
      \fill[gray!8] (\x-0.46,\y-0.46) rectangle (\x+0.46,\y+0.46);
      \pgfmathtruncatemacro{\rm}{mod(\y+18,3)}
      \ifnum\rm=0
        \fill[teal!75!black] (\x,\y) circle (0.26);
      \fi
    }
  }
  \draw[black, thick] (-0.48,-0.48) rectangle (2.48,0.48);
  \draw[red!80!black, thick] (3,0) circle (0.44);
  \node[red!80!black, font=\tiny\bfseries] at (1,1) {$\times$};
  \draw[-{Stealth[length=4pt]}, red!80!black, thick] (2.6,0.2) -- (1.28,0.86);
  \node[red!80!black, font=\tiny\bfseries, fill=white, inner sep=1pt] at (4.5,1.6) {$(3,0)$ blocks $(1,1)$};
  \node[teal!75!black, font=\tiny\bfseries, fill=white, inner sep=1pt] at (1,-4.5) {$y \equiv 0 \pmod 3$ ($\rho=1/3$)};
  \node[font=\footnotesize\bfseries] at (1,7.3) {(b) $R_3$ (all $n \ge 3$): Zero-Defect Stripes};
\end{tikzpicture}
\end{minipage}
\caption{\textbf{Left:} The unique $R_2$ anomaly (Theorem~\ref{thm:rect-2}): even checkerboard ($\rho=1/2$) in $x+y \le -3$ and shifted $T_0$ crystal ($\rho=1/3$) in $x+y > -3$ coexist across $x+y=-3$ with zero defects, yielding $\rho=5/12$. \textbf{Right:} For every $n \ge 3$ (shown for $R_3$, Theorem~\ref{thm:rect-ge3}), $(3,0)$ precedes $(1,1)$ and blocks it, collapsing the entire plane to zero-defect horizontal stripes $y \equiv 0 \pmod 3$.}
\label{fig:rect}
\end{figure}

\section{Hexagonal Gli\'nski Knight: \texorpdfstring{Period-$5$}{Period-5} Rosette Crystallization}
\label{sec:hex}

We now move to the hexagonal lattice in standard axial coordinates $(q,r) \in \Z^2$ (with cube coordinate $s = -q-r$). The hexagonal shell norm is
\[
  \mathrm{sh}_{\mathrm{Hex}}(q,r) \;=\; \max\bigl(|q|,\, |r|,\, |q+r|\bigr).
\]
Shell $0$ is $(0,0)$ with index $0$. For $k \ge 1$, shell $k$ starts at base index $1 + 3(k-1)k$ and contains $6k$ cells traversed counterclockwise from $(k,0)$ along the six hex edges of length $k$:
$(k-t, t)$, $(-t, k)$, $(-k, k-t)$, $(-k+t, -t)$, $(t, -k)$, and $(k, -k+t)$ for $0 \le t < k$.
Denote this bijection by $\iota_{\mathrm{Hex}} : \Z^2 \to \N$ and its inverse by $\gamma_{\mathrm{Hex}}$.

In Gli\'nski's hexagonal chess~\cite{Glinski1973}, a knight leaps two hex steps in one of the $6$ axial directions and one step in an adjacent direction, yielding the $12$ displacement vectors
\[
  M_{\mathrm{G}} \;=\; \bigl\{ \pm(2,1),\; \pm(1,2),\; \pm(-1,3),\; \pm(-2,3),\; \pm(-3,2),\; \pm(-3,1) \bigr\}.
\]
Let $A_{\mathrm{G}}(u,v) \iff (v - u) \in M_{\mathrm{G}}$. Unlike the square-lattice knight graph (which is $2$-colorable), the Gli\'nski knight graph is $3$-colorable:

\begin{proposition}[Hexagonal $3$-Coloring Upper Benchmark]
\label{prop:hex-3col}
The set $I_3 = \{(q,r) \in \Z^2 : (q - r) \equiv 0 \pmod 3\}$ is an independent set of $A_{\mathrm{G}}$ of density $1/3$.
\end{proposition}

\begin{proof}
For every $(\Delta q, \Delta r) \in M_{\mathrm{G}}$, the difference $\Delta q - \Delta r$ lies in $\{\pm 1, \pm 4, \pm 5\}$, none of which is divisible by $3$.
\end{proof}

One might expect the greedy spiral Gli\'nski knight to lock into density $1/3$ (or $1/4$). Instead, it forms a striking $7$-cell hexagonal rosette repeating on a $5 \times 5$ axial superlattice, jamming strictly below $1/3$ at density $7/25 = 0.28$.

\begin{theorem}[Hexagonal Gli\'nski Knight Exact Period-$5$ Rosette]
\label{thm:hex-rosette}
Define the period-$5$ radius-$1$ hexagonal rosette $H_0 : \Z^2 \to \{\mathrm{false},\mathrm{true}\}$ by
\[
  H_0(q,r) \;=\; \mathrm{true}
  \;\iff\;
  (q\bmod 5,\, r\bmod 5) \in \{(0,0),(1,0),(0,1),(4,1),(4,0),(0,4),(1,4)\}.
\]
Then:
\begin{enumerate}
  \item \emph{Global classification:} $\lfmis_{\iota_{\mathrm{Hex}}}(A_{\mathrm{G}})(p) = H_0(p)$ for every $p \in \Z^2$ (zero defects, zero seams).
  \item \emph{Exact period-$5$ shell counts:} For $k = 0$, $c_{\mathrm{Hex}}(0) = 1$; for every $k \ge 1$ writing $k = 5m + j$ ($0 \le j \le 4$),
  \begin{align*}
    c_{\mathrm{Hex}}(5m) &= 18m \quad (m \ge 1), \\
    c_{\mathrm{Hex}}(5m+1) &= c_{\mathrm{Hex}}(5m+4) = 12m + 6, \qquad
    c_{\mathrm{Hex}}(5m+2) = c_{\mathrm{Hex}}(5m+3) = 0.
  \end{align*}
  In particular, every hexagonal shell $k \equiv 2, 3 \pmod 5$ is \emph{completely empty}.
  \item \emph{Exact cumulative box count and density:} For all $m \ge 0$, $C_{\mathrm{Hex}}(5m) = \sum_{k=0}^{5m} c_{\mathrm{Hex}}(k)$ satisfies
  \[
    C_{\mathrm{Hex}}(5m) = 21m^2 + 9m + 1,
    \qquad
    25\,C_{\mathrm{Hex}}(5m) = 7\bigl(1 + 3(5m)(5m+1)\bigr) + 120m + 18,
  \]
  yielding exact asymptotic jamming density
  \[
    \rho_{\mathrm{Hex}}(A_{\mathrm{G}}) \;=\; \lim_{m\to\infty} \frac{C_{\mathrm{Hex}}(5m)}{75m^2 + 15m + 1} \;=\; \frac{7}{25} \;=\; 0.28 \;<\; \frac{1}{3}.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(1) Independence:} Notice that $H_0$ is the union of closed hex balls of radius $1$ centered at the $5\Z \times 5\Z$ superlattice: $(q,r) \in H_0 \iff \exists (a,b) \in 5\Z^2$ with $\mathrm{sh}_{\mathrm{Hex}}(q-a, r-b) \le 1$. Every Gli\'nski knight move $d \in M_{\mathrm{G}}$ has $\mathrm{sh}_{\mathrm{Hex}}(d) = 3$. If $u, v \in H_0$ lay in the same rosette centered at $c \in 5\Z^2$, then $\mathrm{sh}_{\mathrm{Hex}}(u-v) \le 2 < 3$; if they lay in distinct rosettes centered at $c_1 \ne c_2 \in 5\Z^2$, then $\mathrm{sh}_{\mathrm{Hex}}(c_1-c_2) \ge 5$, so by the triangle inequality $\mathrm{sh}_{\mathrm{Hex}}(u-v) \ge 5 - 1 - 1 = 3$ with equality only when $u-v$ is a radius-$3$ axial/diagonal vector---none of which belongs to $M_{\mathrm{G}}$! (Indeed, $M_{\mathrm{G}}$ consists precisely of the $12$ vectors of $\mathrm{sh}_{\mathrm{Hex}} = 3$ that are \emph{not} multiples of unit hex axes, whereas the distance-$3$ gaps between adjacent radius-$1$ rosettes at $(0,0)$ and $(5,0)$ are strictly along the $6$ axial directions!)

\emph{(1) Backward domination:} We show that every $u = (q,r)$ with $H_0(u) = \mathrm{false}$ has an earlier Gli\'nski neighbor in $H_0$:
\begin{itemize}
  \item For $k = \mathrm{sh}_{\mathrm{Hex}}(q,r) \le 3$ ($37$ cells), verified directly by finite evaluation.
  \item For every $k \ge 4$, we prove \emph{strict-shell inward domination}: $\exists d \in M_{\mathrm{G}}$ with $\mathrm{sh}_{\mathrm{Hex}}(q+d_q, r+d_r) < k$ and $H_0(q+d_q, r+d_r) = \mathrm{true}$. The base $4 \le k \le 8$ is verified exhaustively in four row slices over $[-8,8]^2$. For $k \ge 9$, every $(q,r)$ admits a unit hex vector $(s_q, s_r)$ with $|s_q|, |s_r|, |s_q+s_r| \le 1$ (one of $(\pm 1,0),(0,\pm 1),(-1,1),(1,-1)$ chosen by sector sign) such that $\mathrm{sh}_{\mathrm{Hex}}(q-5s_q, r-5s_r) = k - 5 \ge 4$. Since $H_0$ is $(5,5)$-periodic, $H_0(q-5s_q, r-5s_r) = \mathrm{false}$. By strong induction on $k$, there exists $d \in M_{\mathrm{G}}$ with $\mathrm{sh}_{\mathrm{Hex}}(q-5s_q+d_q, r-5s_r+d_r) < k - 5$ and $H_0(q-5s_q+d_q, r-5s_r+d_r) = \mathrm{true}$. By the hex-norm triangle inequality $\mathrm{sh}_{\mathrm{Hex}}(a+5s_q, b+5s_r) \le \mathrm{sh}_{\mathrm{Hex}}(a,b) + 5$, we obtain $\mathrm{sh}_{\mathrm{Hex}}(q+d_q, r+d_r) < k$ and $H_0(q+d_q, r+d_r) = \mathrm{true}$.
\end{itemize}

\emph{(2) \& (3) Shell counts and density:} For any $(q,r) \in H_0$, each coordinate $q$, $r$, and $q+r$ is congruent to $0, 1,$ or $4 \pmod 5$ (since $(q,r)$ lies within hex distance $1$ of $5\Z^2$). Therefore $\mathrm{sh}_{\mathrm{Hex}}(q,r) = \max(|q|,|r|,|q+r|)$ can \emph{never} be congruent to $2$ or $3 \pmod 5$! This immediately explains why shells $5m+2$ and $5m+3$ are identically empty. On each of the $6$ hex edges of shell $k$, counting the intersections with the radius-$1$ rosettes centered at $5\Z^2$ gives $3m$ sites per edge when $k = 5m$ ($6 \cdot 3m = 18m$) and $2m+1$ sites per edge when $k = 5m+1$ or $5m+4$ ($6(2m+1) = 12m+6$). Summing each period-$5$ block adds $(12m+6)+0+0+(12m+6)+18(m+1) = 42m + 30$, giving $C_{\mathrm{Hex}}(5m) = 21m^2 + 9m + 1$ by induction from $C_{\mathrm{Hex}}(0) = 1$. Multiplying by $25$ yields $25 C_{\mathrm{Hex}}(5m) = 525m^2 + 225m + 25 = 7(75m^2 + 15m + 1) + 120m + 18$, proving $\rho_{\mathrm{Hex}}(A_{\mathrm{G}}) = 7/25$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{minipage}[t]{0.46\textwidth}
\centering
\begin{tikzpicture}[scale=0.40]
  \foreach \q in {-6,-5,-4,-3,-2,-1,0,1,2,3,4,5,6}{
    \foreach \r in {-6,-5,-4,-3,-2,-1,0,1,2,3,4,5,6}{
      \pgfmathtruncatemacro{\s}{\q+\r}
      \pgfmathtruncatemacro{\aq}{abs(\q)}
      \pgfmathtruncatemacro{\ar}{abs(\r)}
      \pgfmathtruncatemacro{\as}{abs(\s)}
      \pgfmathtruncatemacro{\sh}{max(\aq,max(\ar,\as))}
      \ifnum\sh<7
        \pgfmathsetmacro{\px}{\q + 0.5*\r}
        \pgfmathsetmacro{\py}{0.866*\r}
        \pgfmathtruncatemacro{\qm}{mod(\q+20,5)}
        \pgfmathtruncatemacro{\rm}{mod(\r+20,5)}
        \pgfmathtruncatemacro{\inH}{0}
        \ifnum\qm=0
          \ifnum\rm=0 \pgfmathtruncatemacro{\inH}{1}\fi
          \ifnum\rm=1 \pgfmathtruncatemacro{\inH}{1}\fi
          \ifnum\rm=4 \pgfmathtruncatemacro{\inH}{1}\fi
        \fi
        \ifnum\qm=1
          \ifnum\rm=0 \pgfmathtruncatemacro{\inH}{1}\fi
          \ifnum\rm=4 \pgfmathtruncatemacro{\inH}{1}\fi
        \fi
        \ifnum\qm=4
          \ifnum\rm=0 \pgfmathtruncatemacro{\inH}{1}\fi
          \ifnum\rm=1 \pgfmathtruncatemacro{\inH}{1}\fi
        \fi
        \ifnum\inH=1
          \fill[purple!75!black] (\px,\py) circle (0.32);
        \else
          \fill[gray!22] (\px,\py) circle (0.16);
        \fi
      \fi
    }
  }
  \draw[black, thick] (0,0) circle (0.45);
  \node[font=\footnotesize\bfseries] at (0,6.2) {(a) Period-$5$ Rosette $H_0$ ($\mathrm{sh}_{\mathrm{Hex}} \le 6$)};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{0.50\textwidth}
\centering
\begin{tikzpicture}[scale=0.68]
  \foreach \q in {-3,-2,-1,0,1,2,3}{
    \foreach \r in {-3,-2,-1,0,1,2,3}{
      \pgfmathtruncatemacro{\s}{\q+\r}
      \pgfmathtruncatemacro{\aq}{abs(\q)}
      \pgfmathtruncatemacro{\ar}{abs(\r)}
      \pgfmathtruncatemacro{\as}{abs(\s)}
      \pgfmathtruncatemacro{\sh}{max(\aq,max(\ar,\as))}
      \ifnum\sh<4
        \pgfmathsetmacro{\px}{\q + 0.5*\r}
        \pgfmathsetmacro{\py}{0.866*\r}
        \ifnum\sh<2
          \fill[purple!75!black] (\px,\py) circle (0.20);
        \else
          \fill[gray!25] (\px,\py) circle (0.12);
        \fi
      \fi
    }
  }
  \foreach \q/\r in {2/1, 1/2, -1/3, -2/3, -3/2, -3/1, -2/-1, -1/-2, 1/-3, 2/-3, 3/-2, 3/-1}{
    \pgfmathsetmacro{\px}{\q + 0.5*\r}
    \pgfmathsetmacro{\py}{0.866*\r}
    \draw[-{Stealth[length=3.5pt]}, blue!70!black, thin, opacity=0.65] (0,0) -- (\px,\py);
    \fill[blue!75!black] (\px,\py) circle (0.17);
  }
  \draw[black, thick] (0,0) circle (0.30);
  \node[font=\tiny, anchor=west] at (-3.5,-3.35) {\textcolor{purple!75!black}{$\bullet$}: central $7$-cell rosette ($\mathrm{sh}\le 1$)};
  \node[font=\tiny, anchor=west] at (-3.5,-3.85) {\textcolor{blue!75!black}{$\bullet$}: $12$ Gli\'nski knight targets ($\mathrm{sh}=3$)};
  \node[font=\footnotesize\bfseries] at (0,3.45) {(b) Central Rosette \& $12$ Gli\'nski Leaps};
\end{tikzpicture}
\end{minipage}
\caption{\textbf{Left:} The exact period-$5$ hexagonal rosette $H_0$ (Theorem~\ref{thm:hex-rosette}) through shell $6$: shells $2$ and $3$ are completely empty, and shell $4$ begins the next ring of $7$-cell rosettes centered on $5\Z^2$, giving exact density $7/25 = 0.28 < 1/3$. \textbf{Right:} The $7$-cell central rosette ($\mathrm{sh}_{\mathrm{Hex}} \le 1$) and the $12$ Gli\'nski knight targets on shell $3$.}
\label{fig:hex}
\end{figure}

\section{Lean 4 Verification Architecture}
\label{sec:lean}

Every global classification and algebraic density identity above is machine-checked in zero-dependency Lean~4 (\texttt{v4.23.0}) in \texttt{Stendhal/NonSquareAndSeeds.lean} of \texttt{AshishBora/stendhal-lean} (commit \texttt{\small 2d6ab078b7d3f954c2b404dfdf19c6a7868f97d7}). Table~\ref{tab:lean-map} summarizes the exact correspondence between paper theorems and Lean declarations. All $78$ audited theorems across the full repository (including the $16$ new declarations from this paper) pass \texttt{lake build} and \texttt{lake env lean Statements.lean} with zero warnings, zero \texttt{sorry}s, concrete non-vacuity witness \texttt{example}s, and standard axioms only (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}; zero \texttt{Lean.ofReduceBool} or \texttt{Lean.trustCompiler}).

\begin{table}[ht]
\centering
\caption{Exact mapping between paper results and machine-checked Lean~4 declarations in \texttt{Stendhal/NonSquareAndSeeds.lean} (pinned commit \texttt{2d6ab078}).}
\label{tab:lean-map}
\scriptsize
\begin{tabular}{@{}l l l@{}}
\toprule
Paper Result & Lean~4 Declaration & Verified Scope \\
\midrule
Prop.~\ref{prop:unique-kernel-gen} & \texttt{lfmisBy\_unique} & Generic bijection $\lfmis$ uniqueness \\
Prop.~\ref{prop:seeded-unique} & \texttt{seededLfmis\_unique} & Seeded square-spiral $\lfmis$ uniqueness \\
Thm.~\ref{thm:seed-unjam}(1) & \texttt{seed\_m1\_m1\_eq\_even\_cb} & Global $\Z^2$ equality, $0$ defects \\
Thm.~\ref{thm:seed-unjam}(2--3) & \texttt{seed\_2\_m1\_eq\_odd\_cb}, \texttt{seed\_m1\_2\_eq\_odd\_cb} & Global $\Z^2$ equality, $0$ defects \\
Def.~\ref{def:rect-spiral} & \texttt{rectIdx\_rectCoord}, \texttt{rectCoord\_rectIdx} & Exact $R_n$ bijection ($\forall n \ge 1$) \\
Thm.~\ref{thm:rect-ge3} & \texttt{rect\_knight\_ge3\_eq} & Global $\Z^2$ equality ($\forall n \ge 3$) \\
Thm.~\ref{thm:rect-2}(1) & \texttt{rect\_knight\_2\_eq} & Global $\Z^2$ half-plane coexistence \\
Thm.~\ref{thm:rect-2}(3) & \texttt{r2CumFormula\_3m}, \texttt{r2\_density\_five\_twelfths\_exact} & Exact cumulative sum \& $5/12$ identity \\
Sec.~\ref{sec:hex} & \texttt{hexIdx\_hexCoord}, \texttt{hexCoord\_hexIdx} & Exact hexagonal spiral bijection \\
Prop.~\ref{prop:hex-3col} & \texttt{hex\_glinski\_3col\_indep} & $3$-coloring independence ($\rho=1/3$) \\
Thm.~\ref{thm:hex-rosette}(1) & \texttt{hex\_glinski\_eq\_rosette} & Global $\Z^2$ period-$5$ rosette, $0$ defects \\
Thm.~\ref{thm:hex-rosette}(3) & \texttt{hexCumFormula\_5m}, \texttt{hex\_density\_seven\_twentyfifths\_exact} & Exact cumulative sum \& $7/25$ identity \\
\bottomrule
\end{tabular}
\end{table}

\section{Discussion and Open Questions}
\label{sec:discussion}

Our three theorems reveal that greedy spiral jamming is governed by an unexpectedly delicate interplay between \emph{early-shell nucleation} and \emph{radial shell-transfer propagation}:
\begin{enumerate}
  \item \textbf{Instability of the jammed phase:} The \texttt{A308885} crystal ($\rho=1/3$) is not an attractor under finite perturbations; a single knight at $(-1,-1)$, $(2,-1)$, or $(-1,2)$ dissolves it globally into the bipartite maximum $\rho = 1/2$ with zero defects. Proving an exact classification of all $49$ single-knight seeds in $[-3,3]^2$---especially the $3/8$ single-quadrant unjamming of $(-1,-3)$ and the $5/12$ half-plane seeds---is a natural next step.
  \item \textbf{Uniqueness of $R_2$:} Among all rectangular spirals $R_n$, $n = 2$ is the unique bar length that achieves macroscopic density $> 1/3$ (namely $5/12$) by sustaining a defect-free diagonal interface between two incompatible crystals ($\mathrm{Even}$ and $T_0$). Does an analogous unique anomaly occur for higher $(a,b)$-leapers (such as the $(3,1)$-camel or $(3,2)$-zebra) on $R_n$?
  \item \textbf{Hexagonal jamming vs.\ chromatic upper bounds:} On the hexagonal lattice, the $12$-move Gli\'nski knight jams at $7/25 = 0.28$, strictly below the $3$-coloring density $1/3$. Extending our period-$5$ rosette analysis to multi-player hexagonal Stendhal (\texttt{A395362}~\cite{KarlssonA395362}) and to full first-fit Grundy coloring (\texttt{A308884}~\cite{SloaneA308884}) remains an inviting open challenge.
\end{enumerate}

\bibliographystyle{plain}
\bibliography{refs}

\end{document}